\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}

\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\RR}{\mathbb R}

\newcommand{\ZZ}{\mathbb Z}
\title[The only space whose motions can be added]{The only space whose motions can be added:\\ why three dimensions}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\begin{document}
\begin{abstract}
Why does space have three dimensions? In the previous works of this series we added the motions of a tetrahedron, and we found a crystal. But a tetrahedron lives in dimension three, hence the number three was in the hypotheses. Here we remove it. We take a body in a space of any dimension, and we ask four things. The sum of two of its motions is again a motion, up to its size. Some motion can turn a sum. The sums form a crystal. The body prefers no line, i.e., no line is sent into itself by all its motions. We prove that then the space has dimension three, and that the motions are the ones of the tetrahedron. None of the four requests can be omitted. The reason is in the mirrors. In dimension three a rotation is made with two mirrors, and motions of this type can be added. In dimension four there are rotations that need four mirrors, and four mirrors have a volume, that destroys the sum. In the plane the sum is always possible, but no motion turns anything. The bound does not depend on the way in which the motions are represented, if no turn is forgotten. The regular bodies of all the dimensions show the theorem at work. Only the simplices make a crystal, and among them only the tetrahedron has the other properties. In its crystal the elements whose square is $-1$ are exactly six, and they are the six doors, up, down, front, back, right and left, from which in a previous work we built space. The honest counterpart is that the four requests are assumed, that we do not know why places should be sums of motions, and that the six doors are not a second proof of the number three.
\end{abstract}
\maketitle

\section{Introduction: two mirrors}
Open two mirrors like a book and look at yourself. In each mirror you see your image with the right and the left exchanged. But in the corner there is another image, that is reflected twice, and it is not exchanged. It is you, only turned. If the angle between the mirrors is $\theta$ the turn is of $2\theta$ (Fig.~\ref{fig:mir}, on the left). \emph{Two mirrors make a turn}, and in our space every turn around a point can be made with two mirrors.

In a space with four dimensions this is false. There one can turn at the same time in two planes that have only one point in common, and for such a motion four mirrors are necessary. In this work we show that this small difference is important. It decides if motions can be added.

\begin{figure}[ht]\centering
\begin{tikzpicture}[line cap=round]
\fill[blue!7] (0,0)--(2.376,1.663) arc(35:75:2.9)--cycle;\draw[blue!65!black,line width=2.2pt] (0,0)--(2.457,1.721);\node[blue!65!black,font=\small] at (3.257,1.721) {mirror $a$};\draw[blue!65!black,line width=2.2pt] (0,0)--(0.776,2.898);\node[blue!65!black,font=\small] at (0.876,3.118) {mirror $b$};\draw[line width=1.5pt,red!75!black,line join=round] (1.733,0.244)--(2.476,0.348);\fill[red!75!black] (2.476,0.348)--(2.437,0.625)--(2.140,0.583)--(2.179,0.306)--cycle;\draw[line width=1.5pt,gray!60,line join=round] (0.822,1.545)--(1.174,2.207);\fill[gray!60] (1.174,2.207)--(1.421,2.076)--(1.280,1.811)--(1.033,1.942)--cycle;\draw[line width=1.5pt,red!75!black,line join=round] (0.061,1.749)--(0.087,2.498);\fill[red!75!black] (0.087,2.498)--(-0.193,2.508)--(-0.203,2.208)--(0.077,2.199)--cycle;\draw[->,>=stealth,thick,red!70!black] (1.436,0.202) arc(8:88:1.45);\draw[thick] (0.614,0.430) arc(35:75:.75);\node[font=\small] at (0.562,0.803) {$\theta$};\node[font=\small,red!70!black] at (1.579,0.575) {$2\theta$};\fill (0,0) circle(.05);\node[font=\small,align=center] at (1.5,-.75) {two mirrors make a turn};
\draw[orange!85!black,thick,fill=orange!12] (6.40,1.35) ellipse(1.2 and 1.2);\draw[->,>=stealth,line width=1.5pt,orange!85!black] (7.152,1.624) arc(20:200:.8);\fill (6.40,1.35) circle(.05);\node[font=\small] at (6.40,2.85) {plane $1,2$};\draw[green!45!black,thick,fill=green!12] (9.60,1.35) ellipse(1.2 and 1.2);\draw[->,>=stealth,line width=1.5pt,green!45!black] (10.352,1.624) arc(20:200:.8);\fill (9.60,1.35) circle(.05);\node[font=\small] at (9.60,2.85) {plane $3,4$};\node[font=\Large] at (8.0,1.35) {$\cdot$};\node[font=\small,align=center] at (8.0,-.75) {in dimension four: two half turns at the same time,\\four mirrors are necessary};\end{tikzpicture}
\caption{\emph{Left: a flag in front of a mirror $a$, its image (grey), and the image of the image in a second mirror $b$. The last flag is the first one, turned by twice the angle of the mirrors. Right: in dimension four there are motions that two mirrors cannot make.}}\label{fig:mir}
\end{figure}

Why do we want to add motions? In \cite{C29} we asked what happens if the motions of a Platonic solid can be added, i.e., if the sum of two motions is again a motion up to its size, and if the sums form a crystal. The answer was that the solid is the tetrahedron, and that the crystal has dimension four. On this crystal the simplest law of motion is the equation of Weyl \cite{C34}, and three waves on it are our families of matter \cite{C7,C29}. But a Platonic solid is an object of dimension three. \emph{Thus the number three was in the hypotheses}, and in \cite{C7} we wrote it among the things that are not explained. Here we remove it, and we ask: \emph{if we only require that motions can be added, in which space are we?}

\begin{table}[ht]\centering\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lccccc}\toprule
dimension $n$ of the space & $1$ & $2$ & $\mathbf3$ & $4$ & $5$\\\midrule
mirrors that are sufficient for a motion & $2$ & $2$ & $\mathbf2$ & $4$ & $4$\\
dimension of the sums, $2^{n-1}$ & $1$ & $2$ & $\mathbf4$ & $8$ & $16$\\
\emph{the sum of two motions is a motion}, up to its size & yes & yes & \textbf{yes} & no & no\\
\emph{a motion can turn a sum} & no & no & \textbf{yes} & yes & yes\\
do nothing, and the directions: $1+n$ & $2$ & $3$ & $\mathbf4$ & $5$ & $6$\\
regular bodies that make a \emph{crystal} & -- & triangle & \textbf{tetrahedron} & $5$-cell & $5$-simplex\\\bottomrule
\end{tabular}\par\vspace{4pt}
\caption{\emph{Synoptic table. Only in the column $n=3$ all the answers are good. The last line contains the regular bodies, that prefer no line.}}\label{tab:syn}
\end{table}

The answer is a body that we can describe without saying its form. We say that a body \emph{prefers no line} if there is no line that all its motions send into itself. A bottle prefers its axis, and a matchbox prefers three lines, while a cube prefers none. The main result (Theorem \ref{thm:main}) is the following.
\begin{quote}\emph{A body prefers no line. The sum of two of its motions is a motion, up to its size, some motion can turn a sum, and the sums form a crystal. Then space has three dimensions, and the motions are the ones of a tetrahedron.}\end{quote}
The dimension is free, and there is no vertex and no face in the hypotheses. The regular bodies of all the dimensions are the place where we can see the theorem (Table \ref{tab:syn}).

\emph{What was known.} That the numbers which describe the rotations of space are four, and that they can be added and divided, is the discovery of Hamilton \cite{Ham}. The generalisation to every dimension is of Clifford \cite{Cli}, and the theorem of Frobenius \cite{Fro} says that the only algebras of finite dimension over the real numbers which are associative and where we can always divide are the real numbers, the complex numbers and the quaternions. The theorems of Sec.~2 are near to these classical facts, and probably an expert would call them an exercise. Dechant \cite{Dec} writes the rotations of a Platonic solid as products of mirrors, he shows that they are the vertices of figures of dimension four, e.g., the tetrahedron gives the $24$-cell, and he remarks that the relation with the quaternions is an accident of dimension three. The motions with sign of a simplex are the double covering of the group of the even permutations, that was studied by Schur \cite{Sch}. The regular bodies of all the dimensions are in the book of Coxeter \cite{Cox}.

There are also other arguments for the number three. Ehrenfest \cite{Ehr} connected the number three with the stability of the orbits of the planets and of the atoms. The subject is discussed by Barrow \cite{Bar}, and by Tegmark \cite{Teg}, who considers also the number of the times. M\"uller and Masanes \cite{MM} obtain the number three from information, i.e., from systems that carry the minimal information on a direction. Daki\'c and Brukner \cite{DB} arrive at it from the interaction of a small system with a large one. An older idea of von Weizs\"acker connects it with the group $SU(2)$ of the simplest quantum alternative, see the review of Lyre \cite{Lyr}. These arguments use a law of force, or observers, or probabilities. Ours uses mirrors, and the request that motions can be added.

\emph{What we add.} We add the theorem on the body that prefers no line, where neither the dimension nor a regular form is assumed, a proof with mirrors in a few lines, the list of the regular bodies that make a crystal in all the dimensions, and the exact relation with the six doors of \cite{C15}. We did not find these steps together in the literature, but our search was short.

In Sec.~2 we add motions, and in Sec.~3 we look at the sums as places. In Sec.~4 we prove the main theorem, and in Sec.~5 we look at the regular bodies. In Sec.~6 we find the six doors. Sec.~7 is about physics, and Sec.~8 contains the accounts.

\section{When can motions be added?}
\subsection{Motions as products of mirrors} Let $\RR^n$ be the ordinary space of dimension $n$, with $n\geq1$. We multiply vectors with one rule only, i.e., \emph{the square of a vector is the square of its length}, $v^2=|v|^2$. The algebra that we obtain is the one of Clifford, and its dimension is $2^n$. From $(a+b)^2=|a+b|^2$ we have
\begin{equation}\label{cl} ab+ba=2\,a\cdot b . \end{equation}
Hence orthogonal vectors anticommute. The product $ab$ is the number $a\cdot b$, plus a part of degree two, that is denoted by $a\wedge b$ and represents the plane of $a$ and $b$.

Let $a$ be a unit vector. The map $x\mapsto-axa$ changes the sign of $a$ and fixes the vectors orthogonal to $a$. It is a mirror. Two mirrors $a$ and $b$ give $x\mapsto g\,x\,\tilde g$ with $g=ba$ and $\tilde g=ab$, i.e., a turn by twice the angle between them. In general we call \emph{motion} a product $g$ of an even number of unit vectors, and we denote by $\tilde g$ the product in the opposite order, so that $g\tilde g=1$. Every rotation of $\RR^n$ around the origin is obtained from exactly two motions, $g$ and $-g$. For this reason we say that a motion is a rotation \emph{with a sign}. For $n\geq2$ a complete turn, made gradually, goes from $1$ to $-1$. The motions form the group $\mathrm{Spin}(n)$, and their sums, with real coefficients, form the even part of the algebra of Clifford, whose dimension is $2^{n-1}$.

\begin{thm}[the space whose motions can be added]\label{thm:add}
The sum of two motions of $\RR^n$ is always a real multiple of a motion if and only if $n\leq3$. In this case the same is true for all the sums with real coefficients.
\end{thm}
\begin{proof}
Let $n\leq3$, and let $x$ be a sum of motions with real coefficients. It is a number $x_0$ plus a part of degree two. In dimension at most three two planes always have a common line, hence every part of degree two is a single product $\beta\,uv$, with $u,v$ orthogonal unit vectors. Then
\begin{equation}\label{two} x=x_0+\beta\,uv=u\,(x_0u+\beta v) , \end{equation}
because $u^2=1$. This is the product of two vectors, i.e., a number times a motion.

Let $n\geq4$. We take four independent unit vectors $a,b,c,d$ and the motion $g=abcd$. Suppose that $1+g=\lambda h$, where $h$ is a motion and $\lambda$ a number. Then
\begin{equation}\label{four} \lambda^2=(1+g)(1+\tilde g)=2+g+\tilde g , \end{equation}
so that $g+\tilde g$ is a number. But the part of degree four of $g$ is $a\wedge b\wedge c\wedge d$, i.e., the volume of the four vectors, that is not zero. In $\tilde g$ the order is reversed, and to reverse four anticommuting factors we need six exchanges, hence the sign does not change. The part of degree four of $g+\tilde g$ is twice the volume, and this is a contradiction.
\end{proof}

In words, \emph{two mirrors can be added, and four mirrors cannot, because four mirrors have a volume}. The simplest example is the motion $w=e_1e_2e_3e_4$ in dimension four, i.e., half a turn in a plane and half a turn in the orthogonal plane, made together (Fig.~\ref{fig:mir}, on the right). If we repeat it we do not find a complete turn $-1$, but two of them, so that $w^2=1$. Hence
\begin{equation}\label{zero} (1+w)(1-w)=0 . \end{equation}
The sum of ``do nothing'' and of the motion $w$ is different from zero, but we cannot divide by it, while a motion can always be undone. The same happens with one mirror $a$, because $(1+a)(1-a)=0$. Hence a mirror cannot be added to a motion in any dimension, and this is why we take only the products of an even number of mirrors.

For $n\leq3$, on the contrary, every sum $x\neq0$ has the inverse $\tilde x/(x\tilde x)$. Hence \emph{the motions of $\RR^n$ can be added if and only if their sums can be divided}. The sums are then the real numbers for $n=1$, the complex numbers for $n=2$ and the quaternions for $n=3$, i.e., the three algebras of the theorem of Frobenius \cite{Fro}.

\subsection{Another representation does not help} We could suspect that we have put the number three in the algebra. One can represent the motions with other matrices, e.g., with the ordinary rotation matrices, without the sign. In dimension two this is sufficient, since the sum of two rotation matrices $2\times2$ is always a multiple of a rotation. In dimension three it is not. If $R$ is half a turn, $1+R$ is different from zero, but it sends to zero the vectors that $R$ reverses. The following theorem says that in no representation the bound changes.

\begin{thm}[every representation]\label{thm:rep}
Let $n\geq2$, and let $\rho$ be a representation of $\mathrm{Spin}(n)$ on a real or complex vector space of finite dimension, that does not send a whole one-parameter group of motions to the identity. For $n=3$ and $n\geq5$ this only means that $\rho$ is not trivial, because the turns of these spaces do not divide into independent parts, as they do for $n=4$. If every sum $\rho(g)+\rho(h)$ is a real multiple of some $\rho(k)$, then $n\leq3$. If $n=3$, then $\rho$, over the complex numbers, consists of copies of the spinor of dimension two, and a complete turn is $-1$.
\end{thm}
\begin{proof}
We can suppose that the matrices $\rho(g)$ are unitary. Let $X$ be the matrix that generates a one-parameter group of motions, so that $\rho(g)=e^{sX}$, and let $i\mu$ be its eigenvalues. The matrix $1+e^{sX}$ is a multiple of a unitary one, hence all the numbers $|1+e^{is\mu}|=2|\cos\frac{s\mu}2|$ are equal, for every $s$. For small $s$ this says that all the $|\mu|$ are equal, hence $X^2=-\mu^2$ is a number.

Let $n\geq4$, and let $X$ and $Y$ generate the turns in the planes $1,2$ and $3,4$. They commute, and also $X+Y$ generates a one-parameter group. The three matrices $X^2$, $Y^2$ and $(X+Y)^2=X^2+Y^2+2XY$ are real numbers, hence also $XY$ is a real number. By hypothesis $X^2$ and $Y^2$ are not zero. Therefore $Y$ is a multiple of $X$, and a combination of $X$ and $Y$ is zero. Then the group that it generates is sent to the identity, against the hypothesis. For $n=3$ the spin $j$ has the eigenvalues $\mu=-j,\dots,j$ for the generator of the turns around an axis. They have the same modulus, different from zero, only for $j=\frac12$.
\end{proof}

The meaning is simple. In dimension four there are \emph{two independent things to turn}, and one number for the size cannot serve both. For $n=3$ the sign of the complete turn, that in \cite{C29} was a part of the hypothesis, is a consequence.

\begin{rem}[one hand in dimension four]\label{rem:hand}
The condition on $\rho$ is necessary. The motions of $\RR^4$ are pairs $(l,r)$ of unit quaternions, that act by $x\mapsto lx\bar r$. The representation $(l,r)\mapsto l$ is the spinor with one hand only. Its sums are again the quaternions, but it does not see the motions $(1,r)$. Hence what a particle with one hand adds are motions of a space with three dimensions. This exception does not give new crystals. With one hand the numbers $g+\tilde g$ take the values $\sqrt2$ or $\frac{1+\sqrt5}2$ for all the regular bodies of dimension four, also for the $5$-cell, and as in Theorem \ref{thm:sim} the sums are dense.
\end{rem}

\section{Places as sums of motions}
Now we look at the sums from another side. In \cite{C29,C34} the points of the world are sums of motions. A motion $g$ sends another motion $h$ to $g\,h\,\tilde g$, i.e., to the same motion seen after the turn $g$. Then it acts on all the sums by $x\mapsto g\,x\,\tilde g$. The motion $1$, that does nothing, remains fixed. Which places do we find?

\begin{thm}[do nothing, and the directions]\label{thm:pla}
\textup{(i)} There is a linear bijection between the sums of motions of $\RR^n$ and the space $\RR\oplus\RR^n$, that commutes with all the motions, if and only if $n=3$. We can choose it so that it sends the unit vector $v$ to the half turn around $v$, and the number $1$ to the motion that does nothing.

\textup{(ii)} Some motion turns some sum if and only if $n\geq3$.
\end{thm}
\begin{proof}
(i) The dimensions are $2^{n-1}$ and $1+n$. They are $1$ and $2$ for $n=1$, and $2$ and $3$ for $n=2$, while for $n\geq4$ the first one is larger. For $n=3$ let $E=e_1e_2e_3$. It commutes with every vector, hence with every motion, and the map $x_0+v\mapsto x_0-vE$ commutes with the motions. For instance $-e_1E=e_3e_2$, that is the half turn in the plane orthogonal to $e_1$. (ii) For $n\leq2$ the motions are the numbers $\pm1$, or the complex numbers of modulus one, and they commute, so that $gx\tilde g=x$. For $n\geq3$ the turns in the planes $1,2$ and $2,3$ do not commute.
\end{proof}

The equation $2^{n-1}=n+1$, alone, would be a numerical coincidence. The content of the theorem is that the two spaces are the same space, and that the motions act on them in the same way. We know this fact since the school, i.e., \emph{in dimension three, and only there, a plane is the same thing as an axis}. The planes $e_ie_j$ are $\frac12n(n-1)$, that is equal to $n$ only for $n=3$.

Thus a sum of motions of our space is a number and an arrow,
\begin{equation}\label{q} x=x_0+x_1i+x_2j+x_3k,\qquad i=e_3e_2,\quad j=e_1e_3,\quad k=e_2e_1 , \end{equation}
with the usual rules $i^2=j^2=k^2=-1$ and $ij=k$. For the rotations the arrow is a vector of the ordinary space, where the body is. A mirror sees a difference, because the image of an arrow of this type has the opposite sense, as it happens for the axis of a wheel. Here we use only the rotations. In \cite{C29,C34} the number is the time, but this is a choice.

We have now two roads to three. The first one asks that \emph{the sum of two motions is a motion, and that a motion can turn a sum}. The first request gives $n\leq3$ and the second one gives $n\geq3$. The second road asks that \emph{the places are the directions of space and nothing else, except for the motion that does nothing}. They are not two independent confirmations, because both speak of the same quaternions.

\section{A body that prefers no line}
Now we take a body, and we fix one of its points in the origin. Let $G$ be the group of the motions, with both the signs, that bring it to itself. As in \cite{C29} we consider the set $\ZZ G$ of the sums and differences of the elements of $G$, and we say that the body \emph{makes a crystal} if $\ZZ G$ is discrete. The form of the body is not important, and we speak directly of the group.

\begin{lem}[one plane]\label{lem:pla}
Let $g\neq\pm1$ be a motion of $\RR^n$, and let $1+g$ be a real multiple of a motion. Then $g$ turns only one plane, i.e., $g=c+s\,e$, where $c,s$ are numbers and $e$ is the product of two orthogonal unit vectors.
\end{lem}
\begin{proof}
A rotation turns some planes that are orthogonal to each other. We choose one of them, $E$, where $g$ is not $\pm1$, and we write $g=(c+s\,e)\,Q$. Here $e$ is the product of two orthogonal unit vectors of $E$, so that $e^2=-1$, we have $s\neq0$, and $Q$ is a motion of the space orthogonal to $E$. Let $1+g=\lambda h$, and let $v$ be a vector of $E$. It commutes with $Q$ and anticommutes with $e$, hence
\begin{equation}\label{one} (1+g)\,v\,(1+\tilde g)=v\,\bigl[1+(c-se)^2+(c-se)(Q+\tilde Q)\bigr] . \end{equation}
The left-hand side is $\lambda^2hv\tilde h$, that is a vector. Hence $Q+\tilde Q$ is a number, because its other parts have degree at least four, and they cannot be compensated. By \eqref{four} also $g+\tilde g=c\,(Q+\tilde Q)+s\,e\,(Q-\tilde Q)$ is a number. The last term has degree at least four, hence $Q=\tilde Q$. Then $Q$ is a number, and from $Q\tilde Q=1$ it is $\pm1$.
\end{proof}

In words, \emph{to add a motion to ``do nothing'' we must turn one thing only}. Two mirrors do it, and four independent mirrors do not. Now we ask this for all the motions of the body.

\pagebreak
\begin{thm}[the body that prefers no line]\label{thm:main}
Let $G$ be a group of motions of $\RR^n$, where the dimension $n\geq1$ is free. Suppose that
\begin{itemize}
\item[(a)] the sum of two motions of $G$ is always a real multiple of a motion of the space;
\item[(b)] some motion of $G$ turns some sum of motions of $G$;
\item[(c)] the sums of the motions of $G$ form a crystal;
\item[(d)] no line is sent into itself by all the motions of $G$.
\end{itemize}
Then $n=3$, and $G$ is the group of the $24$ motions of a tetrahedron. Conversely, this group has the four properties, and none of them can be omitted.
\end{thm}
\begin{proof}
By (a) and Lemma \ref{lem:pla} each motion of $G$, different from $\pm1$, turns only one plane.

\emph{Two planes have a common line.} If two planes have only $0$ in common, the product of the two motions has a part of degree four, i.e., the volume of the two planes. Then it does not turn only one plane. But this product is in $G$, and this is a contradiction.

\emph{All the planes are in a space of dimension three.} By (b) there are $g,h$ in $G$ that do not commute, hence their planes $E$ and $F$ are different. They have a common line $L$, and they are in a space $U$ of dimension three. Also the plane $M$ of $gh$ is in $U$, and it does not contain $L$. Indeed let $l$ be a unit vector of $L$, and let $lu$ and $lv$ be the products that represent $E$ and $F$, with $u,v$ orthogonal to $l$. Then $lu\,lv=-uv$, and this part of $gh$ is not zero. Thus $E$, $F$ and $M$ have only $0$ in common. Let $K$ be the plane of another motion, and suppose that it is not in $U$. It has at most one line in $U$, and it must meet $E$, $F$ and $M$ in a line. This line would be in all the three, and this is impossible.

\emph{The end.} The vectors orthogonal to $U$ are fixed by all the motions of $G$. By (d) there are none, except zero, hence $n=3$. The motions have length one, hence by (c) they are a finite number. The finite groups of unit quaternions that make a crystal are listed in \cite{C29}, and the one of the tetrahedron is the only one without an invariant line.

\emph{The converse.} The tetrahedron satisfies (a) by Theorem \ref{thm:add}, and its sums are a crystal \cite{C29}. Two of its half turns around orthogonal axes do not commute, and it prefers no line. Without (a) we have also the $5$-cell, that is the simplex of dimension four, without (b) the triangle in the plane, without (c) the cube, and without (d) a matchbox or a prism with a triangular base. For the crystals of these bodies see \cite{C29} and Theorem \ref{thm:sim}.
\end{proof}

This is the main result of the work. \emph{Neither the number three nor the tetrahedron is in the hypotheses}, and each request excludes something. The first one excludes the large dimensions, the second one the small ones, the third one the quarters and the fifths of a turn, and the last one the matchboxes and the triangular prisms. The crystal is the one of \cite{C29}, i.e., the ring $\mathcal H$ of Hurwitz, that is made of the quaternions whose components are all integers, or all integers plus $\frac12$. It has dimension four, and the $24$ neighbours of the origin are the vertices of the $24$-cell.

The matchbox shows what (d) does. Its eight motions are $\pm1,\pm i,\pm j,\pm k$, and their sums are the quaternions with integer components. This is also a crystal, but each of its three axes is preferred.

\section{The regular bodies of all the dimensions}
\subsection{Which ones make a crystal} We can see the theorem at work on the regular bodies. A regular polytope of $\RR^n$ is the generalisation of the Platonic solids, i.e., a regular polygon for $n=2$, one of the five solids for $n=3$, and so on. For $n=4$ there are six, and for each $n\geq5$ there are three, i.e., the simplex, the cube and the cross, that is the dual of the cube \cite{Cox}. The simplex has $n+1$ vertices, all at the same distance. It is the triangle, the tetrahedron, the $5$-cell, and so on. The centre is in the origin. We consider only the convex ones.

\begin{thm}[only the simplex]\label{thm:sim}
Let $P$ be a regular polytope in $\RR^n$, with $n\geq2$. It makes a crystal if and only if it is a simplex. The crystal has dimension $2^{n-1}$. For the other polytopes the sums are dense.
\end{thm}
\begin{proof}
The symmetries of $P$ are generated by $n$ mirrors $a_1,\dots,a_n$ \cite{Cox}. They are independent unit vectors, two of them that are not consecutive are orthogonal, and $a_i\cdot a_{i+1}=-\cos\frac\pi{p_i}$, where the integers $p_i\geq3$ are the ones of the symbol $\{p_1,\dots,p_{n-1}\}$ of Schl\"afli. The polytope is a simplex if and only if all the $p_i$ are $3$. The elements of the group $G$ of $P$ are the products of an even number of the $a_i$, with both the signs. By \eqref{cl}
\begin{equation}\label{rel} a_i^2=1,\qquad a_ia_{i+1}+a_{i+1}a_i=-2\cos\tfrac\pi{p_i},\qquad a_ia_j+a_ja_i=0\ \text{ otherwise.} \end{equation}
\emph{The simplex.} All the numbers in \eqref{rel} are integers. With these rules every product of the $a_i$ becomes a combination with integer coefficients of the ordered products $a_{i_1}\cdots a_{i_m}$ with $i_1<\dots<i_m$. The $2^{n-1}$ ordered products with $m$ even are motions of $P$, and they are a basis of the space of the sums. Hence $\ZZ G$ is a lattice of dimension $2^{n-1}$.

\emph{The others.} If some $p_i\geq4$, the number $t=2\cos\frac\pi{p_i}$ is in $\ZZ G$, because it is $-(g+\tilde g)$ with $g=a_ia_{i+1}$. We have $1<t<2$. Since $\ZZ G$ is closed also under the product, it contains all the powers of $t-1$, that are different from zero and arrive as near to zero as we want. Thus the real numbers of $\ZZ G$ are dense in $\RR$. We multiply them by the ordered products of above, and we see that $\ZZ G$ is dense in the space of the sums.
\end{proof}

The proof is the usual crystallographic restriction, but the angle that counts is $\frac\pi p$, the one between the mirrors, and not $\frac{2\pi}p$, the one of the turn. In a floor made of tiles we find triangles, squares and hexagons, and if the motions are added with their sign only the triangle remains. Without the sign, i.e., with the ordinary matrices, also these bodies would make a crystal. But then for $n\geq3$ the request (a) is false for every regular body, because the product of two orthogonal mirrors is a half turn. Thus the sign is not a free choice. We computed the nearest neighbours of the origin in the first three crystals. They are $6$, $24$ and $120$, i.e., exactly the motions of the body.

\begin{figure}[t]\centering
\resizebox{.8\textwidth}{!}{\begin{tikzpicture}[line cap=round,line join=round]
\fill[blue!9,rounded corners=6pt] (-1.3,1.95) rectangle (4.25,-8.25);\fill[orange!16,rounded corners=6pt,opacity=.75] (1.6,1.75) rectangle (10.1,-8.05);\draw[green!45!black,line width=1.3pt,rounded corners=6pt,fill=green!30,fill opacity=.38] (-1.5,1.17) rectangle (10.3,-1.17);\node[font=\small,blue!60!black] at (.95,2.22) {the sum of two motions is a motion};\node[font=\small,orange!70!black] at (7.4,2.02) {a motion can turn a place};\node[font=\small,green!35!black,align=left,anchor=west] at (10.4,0) {the sums\\are a\\crystal};\draw[gray!75!black,line width=0.80pt] (-0.693,-0.520)--(0.000,0.680);\draw[gray!75!black,line width=0.80pt] (0.693,-0.520)--(0.000,0.680);\draw[gray!75!black,line width=0.80pt] (0.693,-0.520)--(-0.693,-0.520);\fill[gray!75!black] (0.000,0.680) circle(0.055);\fill[gray!75!black] (-0.693,-0.520) circle(0.055);\fill[gray!75!black] (0.693,-0.520) circle(0.055);
\shade[left color=red!45,right color=red!75] (2.900,0.980)--(1.980,-0.620)--(3.150,-0.950)--cycle;\shade[left color=red!80,right color=red!55!black] (2.900,0.980)--(3.150,-0.950)--(3.850,-0.380)--cycle;\draw[red!30!black,line width=1pt] (2.900,0.980)--(1.980,-0.620)--(3.150,-0.950)--cycle (2.900,0.980)--(3.150,-0.950);\draw[red!30!black,dashed] (1.980,-0.620)--(3.850,-0.380);
\draw[red!30!black,line width=1pt] (2.900,0.980)--(3.850,-0.380)--(3.150,-0.950);\draw[gray!75!black,line width=0.80pt] (4.963,0.222)--(5.800,0.830);\draw[gray!75!black,line width=0.80pt] (5.283,-0.762)--(5.800,0.830);\draw[gray!75!black,line width=0.80pt] (5.283,-0.762)--(4.963,0.222);\draw[gray!75!black,line width=0.80pt] (6.317,-0.762)--(5.800,0.830);\draw[gray!75!black,line width=0.80pt] (6.317,-0.762)--(4.963,0.222);\draw[gray!75!black,line width=0.80pt] (6.317,-0.762)--(5.283,-0.762);\draw[gray!75!black,line width=0.80pt] (6.637,0.222)--(5.800,0.830);\draw[gray!75!black,line width=0.80pt] (6.637,0.222)--(4.963,0.222);\draw[gray!75!black,line width=0.80pt] (6.637,0.222)--(5.283,-0.762);\draw[gray!75!black,line width=0.80pt] (6.637,0.222)--(6.317,-0.762);\fill[gray!75!black] (5.800,0.830) circle(0.055);\fill[gray!75!black] (4.963,0.222) circle(0.055);\fill[gray!75!black] (5.283,-0.762) circle(0.055);\fill[gray!75!black] (6.317,-0.762) circle(0.055);\fill[gray!75!black] (6.637,0.222) circle(0.055);
\draw[gray!75!black,line width=0.80pt] (7.938,0.440)--(8.700,0.880);\draw[gray!75!black,line width=0.80pt] (7.938,-0.440)--(8.700,0.880);\draw[gray!75!black,line width=0.80pt] (7.938,-0.440)--(7.938,0.440);\draw[gray!75!black,line width=0.80pt] (8.700,-0.880)--(8.700,0.880);\draw[gray!75!black,line width=0.80pt] (8.700,-0.880)--(7.938,0.440);\draw[gray!75!black,line width=0.80pt] (8.700,-0.880)--(7.938,-0.440);\draw[gray!75!black,line width=0.80pt] (9.462,-0.440)--(8.700,0.880);\draw[gray!75!black,line width=0.80pt] (9.462,-0.440)--(7.938,0.440);\draw[gray!75!black,line width=0.80pt] (9.462,-0.440)--(7.938,-0.440);\draw[gray!75!black,line width=0.80pt] (9.462,-0.440)--(8.700,-0.880);\draw[gray!75!black,line width=0.80pt] (9.462,0.440)--(8.700,0.880);\draw[gray!75!black,line width=0.80pt] (9.462,0.440)--(7.938,0.440);\draw[gray!75!black,line width=0.80pt] (9.462,0.440)--(7.938,-0.440);\draw[gray!75!black,line width=0.80pt] (9.462,0.440)--(8.700,-0.880);\draw[gray!75!black,line width=0.80pt] (9.462,0.440)--(9.462,-0.440);\fill[gray!75!black] (8.700,0.880) circle(0.055);\fill[gray!75!black] (7.938,0.440) circle(0.055);\fill[gray!75!black] (7.938,-0.440) circle(0.055);\fill[gray!75!black] (8.700,-0.880) circle(0.055);\fill[gray!75!black] (9.462,-0.440) circle(0.055);\fill[gray!75!black] (9.462,0.440) circle(0.055);
\draw[gray!75!black,line width=0.80pt] (-0.636,-1.714)--(-0.636,-2.986);\draw[gray!75!black,line width=0.80pt] (0.636,-2.986)--(-0.636,-2.986);\draw[gray!75!black,line width=0.80pt] (0.636,-1.714)--(-0.636,-1.714);\draw[gray!75!black,line width=0.80pt] (0.636,-1.714)--(0.636,-2.986);\fill[gray!75!black] (-0.636,-2.986) circle(0.055);\fill[gray!75!black] (-0.636,-1.714) circle(0.055);\fill[gray!75!black] (0.636,-2.986) circle(0.055);\fill[gray!75!black] (0.636,-1.714) circle(0.055);
\draw[gray!75!black,line width=0.80pt] (6.164,-3.228)--(6.678,-2.714);\draw[gray!75!black,line width=0.80pt] (5.951,-2.714)--(6.678,-2.714);\draw[gray!75!black,line width=0.80pt] (5.436,-3.228)--(6.164,-3.228);\draw[gray!75!black,line width=0.80pt] (5.436,-3.228)--(5.951,-2.714);\draw[gray!75!black,line width=0.80pt] (6.164,-2.199)--(6.678,-2.714);\draw[gray!75!black,line width=0.80pt] (5.649,-2.714)--(6.164,-3.228);\draw[gray!75!black,line width=0.80pt] (5.649,-2.714)--(6.164,-2.199);\draw[gray!75!black,line width=0.80pt] (5.436,-2.199)--(5.951,-2.714);\draw[gray!75!black,line width=0.80pt] (5.436,-2.199)--(6.164,-2.199);\draw[gray!75!black,line width=0.80pt] (4.922,-2.714)--(5.436,-3.228);\draw[gray!75!black,line width=0.80pt] (4.922,-2.714)--(5.649,-2.714);\draw[gray!75!black,line width=0.80pt] (4.922,-2.714)--(5.436,-2.199);\draw[gray!75!black,line width=0.80pt] (6.678,-1.986)--(6.678,-2.714);\draw[gray!75!black,line width=0.80pt] (6.164,-2.501)--(6.164,-3.228);\draw[gray!75!black,line width=0.80pt] (6.164,-2.501)--(6.678,-1.986);\draw[gray!75!black,line width=0.80pt] (5.951,-1.986)--(5.951,-2.714);\draw[gray!75!black,line width=0.80pt] (5.951,-1.986)--(6.678,-1.986);\draw[gray!75!black,line width=0.80pt] (5.436,-2.501)--(5.436,-3.228);\draw[gray!75!black,line width=0.80pt] (5.436,-2.501)--(6.164,-2.501);\draw[gray!75!black,line width=0.80pt] (5.436,-2.501)--(5.951,-1.986);\draw[gray!75!black,line width=0.80pt] (6.164,-1.472)--(6.164,-2.199);\draw[gray!75!black,line width=0.80pt] (6.164,-1.472)--(6.678,-1.986);\draw[gray!75!black,line width=0.80pt] (5.649,-1.986)--(5.649,-2.714);\draw[gray!75!black,line width=0.80pt] (5.649,-1.986)--(6.164,-2.501);\draw[gray!75!black,line width=0.80pt] (5.649,-1.986)--(6.164,-1.472);\draw[gray!75!black,line width=0.80pt] (5.436,-1.472)--(5.436,-2.199);\draw[gray!75!black,line width=0.80pt] (5.436,-1.472)--(5.951,-1.986);\draw[gray!75!black,line width=0.80pt] (5.436,-1.472)--(6.164,-1.472);\draw[gray!75!black,line width=0.80pt] (4.922,-1.986)--(4.922,-2.714);\draw[gray!75!black,line width=0.80pt] (4.922,-1.986)--(5.436,-2.501);\draw[gray!75!black,line width=0.80pt] (4.922,-1.986)--(5.649,-1.986);\draw[gray!75!black,line width=0.80pt] (4.922,-1.986)--(5.436,-1.472);\fill[gray!75!black] (6.678,-2.714) circle(0.055);\fill[gray!75!black] (6.164,-3.228) circle(0.055);\fill[gray!75!black] (5.951,-2.714) circle(0.055);\fill[gray!75!black] (5.436,-3.228) circle(0.055);\fill[gray!75!black] (6.164,-2.199) circle(0.055);\fill[gray!75!black] (5.649,-2.714) circle(0.055);\fill[gray!75!black] (5.436,-2.199) circle(0.055);\fill[gray!75!black] (4.922,-2.714) circle(0.055);\fill[gray!75!black] (6.678,-1.986) circle(0.055);\fill[gray!75!black] (6.164,-2.501) circle(0.055);\fill[gray!75!black] (5.951,-1.986) circle(0.055);\fill[gray!75!black] (5.436,-2.501) circle(0.055);\fill[gray!75!black] (6.164,-1.472) circle(0.055);\fill[gray!75!black] (5.649,-1.986) circle(0.055);\fill[gray!75!black] (5.436,-1.472) circle(0.055);\fill[gray!75!black] (4.922,-1.986) circle(0.055);
\draw[gray!75!black,line width=0.35pt] (9.258,-3.119)--(9.604,-2.644);\draw[gray!75!black,line width=0.35pt] (9.045,-2.825)--(9.604,-2.644);\draw[gray!75!black,line width=0.35pt] (8.700,-3.300)--(9.258,-3.119);\draw[gray!75!black,line width=0.35pt] (8.700,-3.300)--(9.045,-2.825);\draw[gray!75!black,line width=0.35pt] (9.045,-2.462)--(9.604,-2.644);\draw[gray!75!black,line width=0.35pt] (8.700,-2.937)--(9.258,-3.119);\draw[gray!75!black,line width=0.35pt] (8.700,-2.937)--(9.045,-2.462);\draw[gray!75!black,line width=0.35pt] (8.487,-2.644)--(9.045,-2.825);\draw[gray!75!black,line width=0.35pt] (8.487,-2.644)--(9.045,-2.462);\draw[gray!75!black,line width=0.35pt] (8.142,-3.119)--(8.700,-3.300);\draw[gray!75!black,line width=0.35pt] (8.142,-3.119)--(8.700,-2.937);\draw[gray!75!black,line width=0.35pt] (8.142,-3.119)--(8.487,-2.644);\draw[gray!75!black,line width=0.35pt] (9.258,-2.169)--(9.604,-2.644);\draw[gray!75!black,line width=0.35pt] (8.913,-2.644)--(9.258,-3.119);\draw[gray!75!black,line width=0.35pt] (8.913,-2.644)--(9.258,-2.169);\draw[gray!75!black,line width=0.35pt] (8.700,-2.350)--(9.045,-2.825);\draw[gray!75!black,line width=0.35pt] (8.700,-2.350)--(9.258,-2.169);\draw[gray!75!black,line width=0.35pt] (8.355,-2.825)--(8.700,-3.300);\draw[gray!75!black,line width=0.35pt] (8.355,-2.825)--(8.913,-2.644);\draw[gray!75!black,line width=0.35pt] (8.355,-2.825)--(8.700,-2.350);\draw[gray!75!black,line width=0.35pt] (8.700,-1.987)--(9.045,-2.462);\draw[gray!75!black,line width=0.35pt] (8.700,-1.987)--(9.258,-2.169);\draw[gray!75!black,line width=0.35pt] (8.355,-2.462)--(8.700,-2.937);\draw[gray!75!black,line width=0.35pt] (8.355,-2.462)--(8.913,-2.644);\draw[gray!75!black,line width=0.35pt] (8.355,-2.462)--(8.700,-1.987);\draw[gray!75!black,line width=0.35pt] (8.142,-2.169)--(8.487,-2.644);\draw[gray!75!black,line width=0.35pt] (8.142,-2.169)--(8.700,-2.350);\draw[gray!75!black,line width=0.35pt] (8.142,-2.169)--(8.700,-1.987);\draw[gray!75!black,line width=0.35pt] (7.796,-2.644)--(8.142,-3.119);\draw[gray!75!black,line width=0.35pt] (7.796,-2.644)--(8.355,-2.825);\draw[gray!75!black,line width=0.35pt] (7.796,-2.644)--(8.355,-2.462);\draw[gray!75!black,line width=0.35pt] (7.796,-2.644)--(8.142,-2.169);\draw[gray!75!black,line width=0.35pt] (9.604,-2.056)--(9.604,-2.644);\draw[gray!75!black,line width=0.35pt] (9.258,-2.531)--(9.258,-3.119);\draw[gray!75!black,line width=0.35pt] (9.258,-2.531)--(9.604,-2.056);\draw[gray!75!black,line width=0.35pt] (9.045,-2.238)--(9.045,-2.825);\draw[gray!75!black,line width=0.35pt] (9.045,-2.238)--(9.604,-2.056);\draw[gray!75!black,line width=0.35pt] (8.700,-2.713)--(8.700,-3.300);\draw[gray!75!black,line width=0.35pt] (8.700,-2.713)--(9.258,-2.531);\draw[gray!75!black,line width=0.35pt] (8.700,-2.713)--(9.045,-2.238);\draw[gray!75!black,line width=0.35pt] (9.045,-1.875)--(9.045,-2.462);\draw[gray!75!black,line width=0.35pt] (9.045,-1.875)--(9.604,-2.056);\draw[gray!75!black,line width=0.35pt] (8.700,-2.350)--(8.700,-2.937);\draw[gray!75!black,line width=0.35pt] (8.700,-2.350)--(9.258,-2.531);\draw[gray!75!black,line width=0.35pt] (8.700,-2.350)--(9.045,-1.875);\draw[gray!75!black,line width=0.35pt] (8.487,-2.056)--(8.487,-2.644);\draw[gray!75!black,line width=0.35pt] (8.487,-2.056)--(9.045,-2.238);\draw[gray!75!black,line width=0.35pt] (8.487,-2.056)--(9.045,-1.875);\draw[gray!75!black,line width=0.35pt] (8.142,-2.531)--(8.142,-3.119);\draw[gray!75!black,line width=0.35pt] (8.142,-2.531)--(8.700,-2.713);\draw[gray!75!black,line width=0.35pt] (8.142,-2.531)--(8.700,-2.350);\draw[gray!75!black,line width=0.35pt] (8.142,-2.531)--(8.487,-2.056);\draw[gray!75!black,line width=0.35pt] (9.258,-1.581)--(9.258,-2.169);\draw[gray!75!black,line width=0.35pt] (9.258,-1.581)--(9.604,-2.056);\draw[gray!75!black,line width=0.35pt] (8.913,-2.056)--(8.913,-2.644);\draw[gray!75!black,line width=0.35pt] (8.913,-2.056)--(9.258,-2.531);\draw[gray!75!black,line width=0.35pt] (8.913,-2.056)--(9.258,-1.581);\draw[gray!75!black,line width=0.35pt] (8.700,-1.763)--(8.700,-2.350);\draw[gray!75!black,line width=0.35pt] (8.700,-1.763)--(9.045,-2.238);\draw[gray!75!black,line width=0.35pt] (8.700,-1.763)--(9.258,-1.581);\draw[gray!75!black,line width=0.35pt] (8.355,-2.238)--(8.355,-2.825);\draw[gray!75!black,line width=0.35pt] (8.355,-2.238)--(8.700,-2.713);\draw[gray!75!black,line width=0.35pt] (8.355,-2.238)--(8.913,-2.056);\draw[gray!75!black,line width=0.35pt] (8.355,-2.238)--(8.700,-1.763);\draw[gray!75!black,line width=0.35pt] (8.700,-1.400)--(8.700,-1.987);\draw[gray!75!black,line width=0.35pt] (8.700,-1.400)--(9.045,-1.875);\draw[gray!75!black,line width=0.35pt] (8.700,-1.400)--(9.258,-1.581);\draw[gray!75!black,line width=0.35pt] (8.355,-1.875)--(8.355,-2.462);\draw[gray!75!black,line width=0.35pt] (8.355,-1.875)--(8.700,-2.350);\draw[gray!75!black,line width=0.35pt] (8.355,-1.875)--(8.913,-2.056);\draw[gray!75!black,line width=0.35pt] (8.355,-1.875)--(8.700,-1.400);\draw[gray!75!black,line width=0.35pt] (8.142,-1.581)--(8.142,-2.169);\draw[gray!75!black,line width=0.35pt] (8.142,-1.581)--(8.487,-2.056);\draw[gray!75!black,line width=0.35pt] (8.142,-1.581)--(8.700,-1.763);\draw[gray!75!black,line width=0.35pt] (8.142,-1.581)--(8.700,-1.400);\draw[gray!75!black,line width=0.35pt] (7.796,-2.056)--(7.796,-2.644);\draw[gray!75!black,line width=0.35pt] (7.796,-2.056)--(8.142,-2.531);\draw[gray!75!black,line width=0.35pt] (7.796,-2.056)--(8.355,-2.238);\draw[gray!75!black,line width=0.35pt] (7.796,-2.056)--(8.355,-1.875);\draw[gray!75!black,line width=0.35pt] (7.796,-2.056)--(8.142,-1.581);\fill[gray!75!black] (9.604,-2.644) circle(0.035);\fill[gray!75!black] (9.258,-3.119) circle(0.035);\fill[gray!75!black] (9.045,-2.825) circle(0.035);\fill[gray!75!black] (8.700,-3.300) circle(0.035);\fill[gray!75!black] (9.045,-2.462) circle(0.035);\fill[gray!75!black] (8.700,-2.937) circle(0.035);\fill[gray!75!black] (8.487,-2.644) circle(0.035);\fill[gray!75!black] (8.142,-3.119) circle(0.035);\fill[gray!75!black] (9.258,-2.169) circle(0.035);\fill[gray!75!black] (8.913,-2.644) circle(0.035);\fill[gray!75!black] (8.700,-2.350) circle(0.035);\fill[gray!75!black] (8.355,-2.825) circle(0.035);\fill[gray!75!black] (8.700,-1.987) circle(0.035);\fill[gray!75!black] (8.355,-2.462) circle(0.035);\fill[gray!75!black] (8.142,-2.169) circle(0.035);\fill[gray!75!black] (7.796,-2.644) circle(0.035);\fill[gray!75!black] (9.604,-2.056) circle(0.035);\fill[gray!75!black] (9.258,-2.531) circle(0.035);\fill[gray!75!black] (9.045,-2.238) circle(0.035);\fill[gray!75!black] (8.700,-2.713) circle(0.035);\fill[gray!75!black] (9.045,-1.875) circle(0.035);\fill[gray!75!black] (8.487,-2.056) circle(0.035);\fill[gray!75!black] (8.142,-2.531) circle(0.035);\fill[gray!75!black] (9.258,-1.581) circle(0.035);\fill[gray!75!black] (8.913,-2.056) circle(0.035);\fill[gray!75!black] (8.700,-1.763) circle(0.035);\fill[gray!75!black] (8.355,-2.238) circle(0.035);\fill[gray!75!black] (8.700,-1.400) circle(0.035);\fill[gray!75!black] (8.355,-1.875) circle(0.035);\fill[gray!75!black] (8.142,-1.581) circle(0.035);\fill[gray!75!black] (7.796,-2.056) circle(0.035);
\draw[gray!75!black,line width=0.80pt] (2.150,-2.981)--(2.652,-2.589);\draw[gray!75!black,line width=0.80pt] (2.638,-1.628)--(2.652,-2.589);\draw[gray!75!black,line width=0.80pt] (2.101,-1.886)--(2.150,-2.981);\draw[gray!75!black,line width=0.80pt] (2.101,-1.886)--(2.638,-1.628);\draw[gray!75!black,line width=0.80pt] (3.590,-2.750)--(2.652,-2.589);\draw[gray!75!black,line width=0.80pt] (3.208,-3.199)--(2.150,-2.981);\draw[gray!75!black,line width=0.80pt] (3.208,-3.199)--(3.590,-2.750);\draw[gray!75!black,line width=0.80pt] (3.632,-1.733)--(2.638,-1.628);\draw[gray!75!black,line width=0.80pt] (3.632,-1.733)--(3.590,-2.750);\draw[gray!75!black,line width=0.80pt] (3.230,-2.032)--(2.101,-1.886);\draw[gray!75!black,line width=0.80pt] (3.230,-2.032)--(3.208,-3.199);\draw[gray!75!black,line width=0.80pt] (3.230,-2.032)--(3.632,-1.733);\fill[gray!75!black] (2.652,-2.589) circle(0.055);\fill[gray!75!black] (2.150,-2.981) circle(0.055);\fill[gray!75!black] (2.638,-1.628) circle(0.055);\fill[gray!75!black] (2.101,-1.886) circle(0.055);\fill[gray!75!black] (3.590,-2.750) circle(0.055);\fill[gray!75!black] (3.208,-3.199) circle(0.055);\fill[gray!75!black] (3.632,-1.733) circle(0.055);\fill[gray!75!black] (3.230,-2.032) circle(0.055);
\draw[gray!75!black,line width=0.80pt] (-0.900,-4.700)--(0.000,-3.800);\draw[gray!75!black,line width=0.80pt] (-0.000,-5.600)--(-0.900,-4.700);\draw[gray!75!black,line width=0.80pt] (0.900,-4.700)--(0.000,-3.800);\draw[gray!75!black,line width=0.80pt] (0.900,-4.700)--(-0.000,-5.600);\fill[gray!75!black] (0.000,-3.800) circle(0.055);\fill[gray!75!black] (-0.900,-4.700) circle(0.055);\fill[gray!75!black] (-0.000,-5.600) circle(0.055);\fill[gray!75!black] (0.900,-4.700) circle(0.055);
\draw[gray!75!black,line width=0.80pt] (2.900,-3.720)--(3.856,-4.846);\draw[gray!75!black,line width=0.80pt] (2.900,-3.720)--(2.008,-4.563);\draw[gray!75!black,line width=0.80pt] (2.900,-5.621)--(3.856,-4.846);\draw[gray!75!black,line width=0.80pt] (2.900,-5.621)--(2.008,-4.563);\draw[gray!75!black,line width=0.80pt] (2.453,-5.043)--(3.856,-4.846);\draw[gray!75!black,line width=0.80pt] (2.453,-5.043)--(2.008,-4.563);\draw[gray!75!black,line width=0.80pt] (2.453,-5.043)--(2.900,-3.720);\draw[gray!75!black,line width=0.80pt] (2.453,-5.043)--(2.900,-5.621);\draw[gray!75!black,line width=0.80pt] (3.283,-4.406)--(3.856,-4.846);\draw[gray!75!black,line width=0.80pt] (3.283,-4.406)--(2.008,-4.563);\draw[gray!75!black,line width=0.80pt] (3.283,-4.406)--(2.900,-3.720);\draw[gray!75!black,line width=0.80pt] (3.283,-4.406)--(2.900,-5.621);\fill[gray!75!black] (3.856,-4.846) circle(0.055);\fill[gray!75!black] (2.008,-4.563) circle(0.055);\fill[gray!75!black] (2.900,-3.720) circle(0.055);\fill[gray!75!black] (2.900,-5.621) circle(0.055);\fill[gray!75!black] (2.453,-5.043) circle(0.055);\fill[gray!75!black] (3.283,-4.406) circle(0.055);
\draw[gray!75!black,line width=0.80pt] (5.149,-4.049)--(5.800,-3.780);\draw[gray!75!black,line width=0.80pt] (4.880,-4.700)--(5.800,-3.780);\draw[gray!75!black,line width=0.80pt] (4.880,-4.700)--(5.149,-4.049);\draw[gray!75!black,line width=0.80pt] (5.149,-5.351)--(5.800,-3.780);\draw[gray!75!black,line width=0.80pt] (5.149,-5.351)--(5.149,-4.049);\draw[gray!75!black,line width=0.80pt] (5.149,-5.351)--(4.880,-4.700);\draw[gray!75!black,line width=0.80pt] (5.800,-5.620)--(5.149,-4.049);\draw[gray!75!black,line width=0.80pt] (5.800,-5.620)--(4.880,-4.700);\draw[gray!75!black,line width=0.80pt] (5.800,-5.620)--(5.149,-5.351);\draw[gray!75!black,line width=0.80pt] (6.451,-5.351)--(5.800,-3.780);\draw[gray!75!black,line width=0.80pt] (6.451,-5.351)--(4.880,-4.700);\draw[gray!75!black,line width=0.80pt] (6.451,-5.351)--(5.149,-5.351);\draw[gray!75!black,line width=0.80pt] (6.451,-5.351)--(5.800,-5.620);\draw[gray!75!black,line width=0.80pt] (6.720,-4.700)--(5.800,-3.780);\draw[gray!75!black,line width=0.80pt] (6.720,-4.700)--(5.149,-4.049);\draw[gray!75!black,line width=0.80pt] (6.720,-4.700)--(5.149,-5.351);\draw[gray!75!black,line width=0.80pt] (6.720,-4.700)--(5.800,-5.620);\draw[gray!75!black,line width=0.80pt] (6.720,-4.700)--(6.451,-5.351);\draw[gray!75!black,line width=0.80pt] (6.451,-4.049)--(5.800,-3.780);\draw[gray!75!black,line width=0.80pt] (6.451,-4.049)--(5.149,-4.049);\draw[gray!75!black,line width=0.80pt] (6.451,-4.049)--(4.880,-4.700);\draw[gray!75!black,line width=0.80pt] (6.451,-4.049)--(5.800,-5.620);\draw[gray!75!black,line width=0.80pt] (6.451,-4.049)--(6.451,-5.351);\draw[gray!75!black,line width=0.80pt] (6.451,-4.049)--(6.720,-4.700);\fill[gray!75!black] (5.800,-3.780) circle(0.055);\fill[gray!75!black] (5.149,-4.049) circle(0.055);\fill[gray!75!black] (4.880,-4.700) circle(0.055);\fill[gray!75!black] (5.149,-5.351) circle(0.055);\fill[gray!75!black] (5.800,-5.620) circle(0.055);\fill[gray!75!black] (6.451,-5.351) circle(0.055);\fill[gray!75!black] (6.720,-4.700) circle(0.055);\fill[gray!75!black] (6.451,-4.049) circle(0.055);
\draw[gray!75!black,line width=0.35pt] (8.159,-3.956)--(8.700,-3.780);\draw[gray!75!black,line width=0.35pt] (7.825,-4.416)--(8.700,-3.780);\draw[gray!75!black,line width=0.35pt] (7.825,-4.416)--(8.159,-3.956);\draw[gray!75!black,line width=0.35pt] (7.825,-4.984)--(8.700,-3.780);\draw[gray!75!black,line width=0.35pt] (7.825,-4.984)--(8.159,-3.956);\draw[gray!75!black,line width=0.35pt] (7.825,-4.984)--(7.825,-4.416);\draw[gray!75!black,line width=0.35pt] (8.159,-5.444)--(8.700,-3.780);\draw[gray!75!black,line width=0.35pt] (8.159,-5.444)--(8.159,-3.956);\draw[gray!75!black,line width=0.35pt] (8.159,-5.444)--(7.825,-4.416);\draw[gray!75!black,line width=0.35pt] (8.159,-5.444)--(7.825,-4.984);\draw[gray!75!black,line width=0.35pt] (8.700,-5.620)--(8.159,-3.956);\draw[gray!75!black,line width=0.35pt] (8.700,-5.620)--(7.825,-4.416);\draw[gray!75!black,line width=0.35pt] (8.700,-5.620)--(7.825,-4.984);\draw[gray!75!black,line width=0.35pt] (8.700,-5.620)--(8.159,-5.444);\draw[gray!75!black,line width=0.35pt] (9.241,-5.444)--(8.700,-3.780);\draw[gray!75!black,line width=0.35pt] (9.241,-5.444)--(7.825,-4.416);\draw[gray!75!black,line width=0.35pt] (9.241,-5.444)--(7.825,-4.984);\draw[gray!75!black,line width=0.35pt] (9.241,-5.444)--(8.159,-5.444);\draw[gray!75!black,line width=0.35pt] (9.241,-5.444)--(8.700,-5.620);\draw[gray!75!black,line width=0.35pt] (9.575,-4.984)--(8.700,-3.780);\draw[gray!75!black,line width=0.35pt] (9.575,-4.984)--(8.159,-3.956);\draw[gray!75!black,line width=0.35pt] (9.575,-4.984)--(7.825,-4.984);\draw[gray!75!black,line width=0.35pt] (9.575,-4.984)--(8.159,-5.444);\draw[gray!75!black,line width=0.35pt] (9.575,-4.984)--(8.700,-5.620);\draw[gray!75!black,line width=0.35pt] (9.575,-4.984)--(9.241,-5.444);\draw[gray!75!black,line width=0.35pt] (9.575,-4.416)--(8.700,-3.780);\draw[gray!75!black,line width=0.35pt] (9.575,-4.416)--(8.159,-3.956);\draw[gray!75!black,line width=0.35pt] (9.575,-4.416)--(7.825,-4.416);\draw[gray!75!black,line width=0.35pt] (9.575,-4.416)--(8.159,-5.444);\draw[gray!75!black,line width=0.35pt] (9.575,-4.416)--(8.700,-5.620);\draw[gray!75!black,line width=0.35pt] (9.575,-4.416)--(9.241,-5.444);\draw[gray!75!black,line width=0.35pt] (9.575,-4.416)--(9.575,-4.984);\draw[gray!75!black,line width=0.35pt] (9.241,-3.956)--(8.700,-3.780);\draw[gray!75!black,line width=0.35pt] (9.241,-3.956)--(8.159,-3.956);\draw[gray!75!black,line width=0.35pt] (9.241,-3.956)--(7.825,-4.416);\draw[gray!75!black,line width=0.35pt] (9.241,-3.956)--(7.825,-4.984);\draw[gray!75!black,line width=0.35pt] (9.241,-3.956)--(8.700,-5.620);\draw[gray!75!black,line width=0.35pt] (9.241,-3.956)--(9.241,-5.444);\draw[gray!75!black,line width=0.35pt] (9.241,-3.956)--(9.575,-4.984);\draw[gray!75!black,line width=0.35pt] (9.241,-3.956)--(9.575,-4.416);\fill[gray!75!black] (8.700,-3.780) circle(0.035);\fill[gray!75!black] (8.159,-3.956) circle(0.035);\fill[gray!75!black] (7.825,-4.416) circle(0.035);\fill[gray!75!black] (7.825,-4.984) circle(0.035);\fill[gray!75!black] (8.159,-5.444) circle(0.035);\fill[gray!75!black] (8.700,-5.620) circle(0.035);\fill[gray!75!black] (9.241,-5.444) circle(0.035);\fill[gray!75!black] (9.575,-4.984) circle(0.035);\fill[gray!75!black] (9.575,-4.416) circle(0.035);\fill[gray!75!black] (9.241,-3.956) circle(0.035);
\draw[gray!75!black,line width=0.80pt] (-0.808,-6.787)--(0.000,-6.200);\draw[gray!75!black,line width=0.80pt] (-0.500,-7.738)--(-0.808,-6.787);\draw[gray!75!black,line width=0.80pt] (0.500,-7.738)--(-0.500,-7.738);\draw[gray!75!black,line width=0.80pt] (0.808,-6.787)--(0.000,-6.200);\draw[gray!75!black,line width=0.80pt] (0.808,-6.787)--(0.500,-7.738);\fill[gray!75!black] (0.000,-6.200) circle(0.055);\fill[gray!75!black] (-0.808,-6.787) circle(0.055);\fill[gray!75!black] (-0.500,-7.738) circle(0.055);\fill[gray!75!black] (0.500,-7.738) circle(0.055);\fill[gray!75!black] (0.808,-6.787) circle(0.055);
\draw[gray!75!black,line width=0.80pt] (2.435,-7.755)--(3.039,-7.260);\draw[gray!75!black,line width=0.80pt] (2.273,-6.876)--(3.039,-7.260);\draw[gray!75!black,line width=0.80pt] (2.273,-6.876)--(2.435,-7.755);\draw[gray!75!black,line width=0.80pt] (2.719,-7.854)--(2.435,-7.755);\draw[gray!75!black,line width=0.80pt] (2.394,-6.222)--(2.273,-6.876);\draw[gray!75!black,line width=0.80pt] (3.749,-6.957)--(3.039,-7.260);\draw[gray!75!black,line width=0.80pt] (3.046,-6.405)--(3.039,-7.260);\draw[gray!75!black,line width=0.80pt] (3.046,-6.405)--(2.273,-6.876);\draw[gray!75!black,line width=0.80pt] (3.046,-6.405)--(2.394,-6.222);\draw[gray!75!black,line width=0.80pt] (3.046,-6.405)--(3.749,-6.957);\draw[gray!75!black,line width=0.80pt] (3.380,-7.836)--(3.039,-7.260);\draw[gray!75!black,line width=0.80pt] (3.380,-7.836)--(2.435,-7.755);\draw[gray!75!black,line width=0.80pt] (3.380,-7.836)--(2.719,-7.854);\draw[gray!75!black,line width=0.80pt] (3.380,-7.836)--(3.749,-6.957);\draw[gray!75!black,line width=0.80pt] (1.949,-7.154)--(2.435,-7.755);\draw[gray!75!black,line width=0.80pt] (1.949,-7.154)--(2.273,-6.876);\draw[gray!75!black,line width=0.80pt] (1.949,-7.154)--(2.719,-7.854);\draw[gray!75!black,line width=0.80pt] (1.949,-7.154)--(2.394,-6.222);\draw[gray!75!black,line width=0.80pt] (2.707,-6.758)--(2.719,-7.854);\draw[gray!75!black,line width=0.80pt] (2.707,-6.758)--(2.394,-6.222);\draw[gray!75!black,line width=0.80pt] (2.707,-6.758)--(1.949,-7.154);\draw[gray!75!black,line width=0.80pt] (3.424,-6.255)--(2.394,-6.222);\draw[gray!75!black,line width=0.80pt] (3.424,-6.255)--(3.749,-6.957);\draw[gray!75!black,line width=0.80pt] (3.424,-6.255)--(3.046,-6.405);\draw[gray!75!black,line width=0.80pt] (3.424,-6.255)--(2.707,-6.758);\draw[gray!75!black,line width=0.80pt] (3.685,-7.268)--(2.719,-7.854);\draw[gray!75!black,line width=0.80pt] (3.685,-7.268)--(3.749,-6.957);\draw[gray!75!black,line width=0.80pt] (3.685,-7.268)--(3.380,-7.836);\draw[gray!75!black,line width=0.80pt] (3.685,-7.268)--(2.707,-6.758);\draw[gray!75!black,line width=0.80pt] (3.685,-7.268)--(3.424,-6.255);\fill[gray!75!black] (3.039,-7.260) circle(0.055);\fill[gray!75!black] (2.435,-7.755) circle(0.055);\fill[gray!75!black] (2.273,-6.876) circle(0.055);\fill[gray!75!black] (2.719,-7.854) circle(0.055);\fill[gray!75!black] (2.394,-6.222) circle(0.055);\fill[gray!75!black] (3.749,-6.957) circle(0.055);\fill[gray!75!black] (3.046,-6.405) circle(0.055);\fill[gray!75!black] (3.380,-7.836) circle(0.055);\fill[gray!75!black] (1.949,-7.154) circle(0.055);\fill[gray!75!black] (2.707,-6.758) circle(0.055);\fill[gray!75!black] (3.424,-6.255) circle(0.055);\fill[gray!75!black] (3.685,-7.268) circle(0.055);
\draw[gray!75!black,line width=0.35pt] (4.951,-7.540)--(4.820,-7.050);\draw[gray!75!black,line width=0.35pt] (4.951,-7.540)--(5.800,-8.030);\draw[gray!75!black,line width=0.35pt] (4.951,-7.540)--(5.441,-7.409);\draw[gray!75!black,line width=0.35pt] (4.951,-7.540)--(5.441,-6.691);\draw[gray!75!black,line width=0.35pt] (5.310,-7.899)--(4.820,-7.050);\draw[gray!75!black,line width=0.35pt] (5.310,-7.899)--(5.800,-8.030);\draw[gray!75!black,line width=0.35pt] (5.310,-7.899)--(5.441,-7.409);\draw[gray!75!black,line width=0.35pt] (5.310,-7.899)--(6.159,-7.409);\draw[gray!75!black,line width=0.35pt] (5.310,-7.899)--(4.951,-7.540);\draw[gray!75!black,line width=0.35pt] (5.310,-7.181)--(4.820,-7.050);\draw[gray!75!black,line width=0.35pt] (5.310,-7.181)--(5.800,-8.030);\draw[gray!75!black,line width=0.35pt] (5.310,-7.181)--(6.159,-6.691);\draw[gray!75!black,line width=0.35pt] (5.310,-7.181)--(5.441,-6.691);\draw[gray!75!black,line width=0.35pt] (5.310,-7.181)--(4.951,-7.540);\draw[gray!75!black,line width=0.35pt] (5.669,-7.540)--(4.820,-7.050);\draw[gray!75!black,line width=0.35pt] (5.669,-7.540)--(5.800,-8.030);\draw[gray!75!black,line width=0.35pt] (5.669,-7.540)--(6.159,-6.691);\draw[gray!75!black,line width=0.35pt] (5.669,-7.540)--(6.159,-7.409);\draw[gray!75!black,line width=0.35pt] (5.669,-7.540)--(5.310,-7.899);\draw[gray!75!black,line width=0.35pt] (5.669,-7.540)--(5.310,-7.181);\draw[gray!75!black,line width=0.35pt] (4.951,-6.560)--(4.820,-7.050);\draw[gray!75!black,line width=0.35pt] (4.951,-6.560)--(5.800,-6.070);\draw[gray!75!black,line width=0.35pt] (4.951,-6.560)--(5.441,-7.409);\draw[gray!75!black,line width=0.35pt] (4.951,-6.560)--(5.441,-6.691);\draw[gray!75!black,line width=0.35pt] (4.951,-6.560)--(4.951,-7.540);\draw[gray!75!black,line width=0.35pt] (5.310,-6.919)--(4.820,-7.050);\draw[gray!75!black,line width=0.35pt] (5.310,-6.919)--(5.800,-6.070);\draw[gray!75!black,line width=0.35pt] (5.310,-6.919)--(5.441,-7.409);\draw[gray!75!black,line width=0.35pt] (5.310,-6.919)--(6.159,-7.409);\draw[gray!75!black,line width=0.35pt] (5.310,-6.919)--(5.310,-7.899);\draw[gray!75!black,line width=0.35pt] (5.310,-6.919)--(4.951,-6.560);\draw[gray!75!black,line width=0.35pt] (5.310,-6.201)--(4.820,-7.050);\draw[gray!75!black,line width=0.35pt] (5.310,-6.201)--(5.800,-6.070);\draw[gray!75!black,line width=0.35pt] (5.310,-6.201)--(6.159,-6.691);\draw[gray!75!black,line width=0.35pt] (5.310,-6.201)--(5.441,-6.691);\draw[gray!75!black,line width=0.35pt] (5.310,-6.201)--(5.310,-7.181);\draw[gray!75!black,line width=0.35pt] (5.310,-6.201)--(4.951,-6.560);\draw[gray!75!black,line width=0.35pt] (5.669,-6.560)--(4.820,-7.050);\draw[gray!75!black,line width=0.35pt] (5.669,-6.560)--(5.800,-6.070);\draw[gray!75!black,line width=0.35pt] (5.669,-6.560)--(6.159,-6.691);\draw[gray!75!black,line width=0.35pt] (5.669,-6.560)--(6.159,-7.409);\draw[gray!75!black,line width=0.35pt] (5.669,-6.560)--(5.669,-7.540);\draw[gray!75!black,line width=0.35pt] (5.669,-6.560)--(5.310,-6.919);\draw[gray!75!black,line width=0.35pt] (5.669,-6.560)--(5.310,-6.201);\draw[gray!75!black,line width=0.35pt] (5.931,-7.540)--(6.780,-7.050);\draw[gray!75!black,line width=0.35pt] (5.931,-7.540)--(5.800,-8.030);\draw[gray!75!black,line width=0.35pt] (5.931,-7.540)--(5.441,-7.409);\draw[gray!75!black,line width=0.35pt] (5.931,-7.540)--(5.441,-6.691);\draw[gray!75!black,line width=0.35pt] (5.931,-7.540)--(4.951,-7.540);\draw[gray!75!black,line width=0.35pt] (6.290,-7.899)--(6.780,-7.050);\draw[gray!75!black,line width=0.35pt] (6.290,-7.899)--(5.800,-8.030);\draw[gray!75!black,line width=0.35pt] (6.290,-7.899)--(5.441,-7.409);\draw[gray!75!black,line width=0.35pt] (6.290,-7.899)--(6.159,-7.409);\draw[gray!75!black,line width=0.35pt] (6.290,-7.899)--(5.310,-7.899);\draw[gray!75!black,line width=0.35pt] (6.290,-7.899)--(5.931,-7.540);\draw[gray!75!black,line width=0.35pt] (6.290,-7.181)--(6.780,-7.050);\draw[gray!75!black,line width=0.35pt] (6.290,-7.181)--(5.800,-8.030);\draw[gray!75!black,line width=0.35pt] (6.290,-7.181)--(6.159,-6.691);\draw[gray!75!black,line width=0.35pt] (6.290,-7.181)--(5.441,-6.691);\draw[gray!75!black,line width=0.35pt] (6.290,-7.181)--(5.310,-7.181);\draw[gray!75!black,line width=0.35pt] (6.290,-7.181)--(5.931,-7.540);\draw[gray!75!black,line width=0.35pt] (6.649,-7.540)--(6.780,-7.050);\draw[gray!75!black,line width=0.35pt] (6.649,-7.540)--(5.800,-8.030);\draw[gray!75!black,line width=0.35pt] (6.649,-7.540)--(6.159,-6.691);\draw[gray!75!black,line width=0.35pt] (6.649,-7.540)--(6.159,-7.409);\draw[gray!75!black,line width=0.35pt] (6.649,-7.540)--(5.669,-7.540);\draw[gray!75!black,line width=0.35pt] (6.649,-7.540)--(6.290,-7.899);\draw[gray!75!black,line width=0.35pt] (6.649,-7.540)--(6.290,-7.181);\draw[gray!75!black,line width=0.35pt] (5.931,-6.560)--(6.780,-7.050);\draw[gray!75!black,line width=0.35pt] (5.931,-6.560)--(5.800,-6.070);\draw[gray!75!black,line width=0.35pt] (5.931,-6.560)--(5.441,-7.409);\draw[gray!75!black,line width=0.35pt] (5.931,-6.560)--(5.441,-6.691);\draw[gray!75!black,line width=0.35pt] (5.931,-6.560)--(4.951,-6.560);\draw[gray!75!black,line width=0.35pt] (5.931,-6.560)--(5.931,-7.540);\draw[gray!75!black,line width=0.35pt] (6.290,-6.919)--(6.780,-7.050);\draw[gray!75!black,line width=0.35pt] (6.290,-6.919)--(5.800,-6.070);\draw[gray!75!black,line width=0.35pt] (6.290,-6.919)--(5.441,-7.409);\draw[gray!75!black,line width=0.35pt] (6.290,-6.919)--(6.159,-7.409);\draw[gray!75!black,line width=0.35pt] (6.290,-6.919)--(5.310,-6.919);\draw[gray!75!black,line width=0.35pt] (6.290,-6.919)--(6.290,-7.899);\draw[gray!75!black,line width=0.35pt] (6.290,-6.919)--(5.931,-6.560);\draw[gray!75!black,line width=0.35pt] (6.290,-6.201)--(6.780,-7.050);\draw[gray!75!black,line width=0.35pt] (6.290,-6.201)--(5.800,-6.070);\draw[gray!75!black,line width=0.35pt] (6.290,-6.201)--(6.159,-6.691);\draw[gray!75!black,line width=0.35pt] (6.290,-6.201)--(5.441,-6.691);\draw[gray!75!black,line width=0.35pt] (6.290,-6.201)--(5.310,-6.201);\draw[gray!75!black,line width=0.35pt] (6.290,-6.201)--(6.290,-7.181);\draw[gray!75!black,line width=0.35pt] (6.290,-6.201)--(5.931,-6.560);\draw[gray!75!black,line width=0.35pt] (6.649,-6.560)--(6.780,-7.050);\draw[gray!75!black,line width=0.35pt] (6.649,-6.560)--(5.800,-6.070);\draw[gray!75!black,line width=0.35pt] (6.649,-6.560)--(6.159,-6.691);\draw[gray!75!black,line width=0.35pt] (6.649,-6.560)--(6.159,-7.409);\draw[gray!75!black,line width=0.35pt] (6.649,-6.560)--(5.669,-6.560);\draw[gray!75!black,line width=0.35pt] (6.649,-6.560)--(6.649,-7.540);\draw[gray!75!black,line width=0.35pt] (6.649,-6.560)--(6.290,-6.919);\draw[gray!75!black,line width=0.35pt] (6.649,-6.560)--(6.290,-6.201);\fill[gray!75!black] (6.780,-7.050) circle(0.035);\fill[gray!75!black] (4.820,-7.050) circle(0.035);\fill[gray!75!black] (5.800,-6.070) circle(0.035);\fill[gray!75!black] (5.800,-8.030) circle(0.035);\fill[gray!75!black] (6.159,-6.691) circle(0.035);\fill[gray!75!black] (5.441,-7.409) circle(0.035);\fill[gray!75!black] (6.159,-7.409) circle(0.035);\fill[gray!75!black] (5.441,-6.691) circle(0.035);\fill[gray!75!black] (4.951,-7.540) circle(0.035);\fill[gray!75!black] (5.310,-7.899) circle(0.035);\fill[gray!75!black] (5.310,-7.181) circle(0.035);\fill[gray!75!black] (5.669,-7.540) circle(0.035);\fill[gray!75!black] (4.951,-6.560) circle(0.035);\fill[gray!75!black] (5.310,-6.919) circle(0.035);\fill[gray!75!black] (5.310,-6.201) circle(0.035);\fill[gray!75!black] (5.669,-6.560) circle(0.035);\fill[gray!75!black] (5.931,-7.540) circle(0.035);\fill[gray!75!black] (6.290,-7.899) circle(0.035);\fill[gray!75!black] (6.290,-7.181) circle(0.035);\fill[gray!75!black] (6.649,-7.540) circle(0.035);\fill[gray!75!black] (5.931,-6.560) circle(0.035);\fill[gray!75!black] (6.290,-6.919) circle(0.035);\fill[gray!75!black] (6.290,-6.201) circle(0.035);\fill[gray!75!black] (6.649,-6.560) circle(0.035);
\node[font=\small,align=center] at (8.70,-7.05) {no other\\regular body};\node[font=\small] at (0.00,-8.55) {$n=2$};\node[font=\small] at (2.90,-8.55) {$n=3$};\node[font=\small] at (5.80,-8.55) {$n=4$};\node[font=\small] at (8.70,-8.55) {$n=5$, and more};\node[font=\small,rotate=90] at (-1.75,0.00) {simplex};\node[font=\small,rotate=90] at (-1.75,-2.35) {cube};\node[font=\small,rotate=90] at (-1.75,-4.70) {cross};\node[font=\small,rotate=90] at (-1.75,-7.05) {others};\end{tikzpicture}}
\caption{\emph{Some of the regular bodies, by dimension. The bodies of dimension four and five are drawn in projection. None of them prefers a line. Each of the other three requests of Theorem \ref{thm:main} is a region, and only the tetrahedron is in all of them.}}\label{fig:reg}
\end{figure}

\subsection{The three simplices}
\begin{cor}[the regular bodies]\label{thm:tet}
Among the regular polytopes of all the dimensions $n\geq2$, only the tetrahedron satisfies \textup{(a)}, \textup{(b)} and \textup{(c)}.
\end{cor}
\begin{proof}
If $n\geq4$ the product $g=a_1a_2a_3a_4$ of the first four mirrors is a motion of $P$, and by the proof of Theorem \ref{thm:add} the sum $1+g$ is not a multiple of a motion, against (a). If $n=2$ all the motions commute, against (b). For $n=3$ we use (c) and Theorem \ref{thm:sim}.
\end{proof}
The regular bodies prefer no line, hence this is also a consequence of Theorem \ref{thm:main} (Fig.~\ref{fig:reg}).

The other two simplices deserve a comment. The motions of the $5$-cell make a crystal of dimension eight. So it is not the discreteness that fails in dimension four. What fails is that \emph{the points of the crystal are not motions any more}. For instance, let $g$ be a rotation that turns two orthogonal planes by $72^\circ$ and by $144^\circ$, with the sign such that $g^5=1$. The sum $1+g$ has two lengths, one for each hand, and they are $2\cos36^\circ$ and $2\cos72^\circ$.

The triangle is the little brother of the tetrahedron. Its six motions are the ones that turn a face of the tetrahedron, and its crystal is the usual triangular lattice of the plane. We must also say that the triangle has the field with four elements and the three waves that in \cite{C29} are the families, because its sums modulo $2$ are again $\{0,1,\omega,\omega^2\}$. \emph{Hence the number of the families does not choose the tetrahedron.} What the triangle does not have is a motion that turns a place.

\section{The six doors}
In \cite{C15} we built space in a different way. We took rooms with six doors, up, down, front, back, right and left, and we glued each door to a door of the next room. We proved that the doors are opposite in pairs and that the dimension is three, if (a) the rule treats the six doors in the same way, (b) the displacements commute and have no other relation, (c) the rooms are infinitely many. The number six was assumed. Now we can look for the doors among the motions.

\begin{thm}[the doors]\label{thm:doo}
\textup{(i)} In the crystal $\mathcal H$ of the tetrahedron the equation $x^2=-1$ has exactly six solutions, $\pm i,\pm j,\pm k$. They are the half turns of the tetrahedron, with their sign, and their axes join the middle points of opposite edges.

\textup{(ii)} Let us glue the door $d$ of the room $x$ to the door $-d$ of the room $x+d$, where $d$ is one of these six motions. Then the hypotheses (a), (b), (c) of \cite{C15} are satisfied. The rooms that we reach from $0$ are all the elements of $\mathcal H$ whose real part is zero, i.e., a cubic lattice in the space of the arrows. If each room is a complete graph $K_6$, with the doors as vertices, the doors at distance less than $R$ from a given one are $4R^3-6R^2+3$.
\end{thm}
\begin{proof}
(i) If $x^2=-1$ then $|x|=1$, and the elements of $\mathcal H$ of length one are the $24$ motions. From $x^{-1}=-x$ and $x^{-1}=\bar x$ we see that the real part is zero, and among the $24$ motions this leaves $\pm i,\pm j,\pm k$. The square is $-1$, i.e., a complete turn, hence they are half turns. (ii) The rule sends $d$ to $-d$. The conjugations by the motions of the tetrahedron commute with it, and they carry $i$ to each of the six doors, because the tetrahedron has a third of a turn that sends $i$ to $j$ to $k$, and $jij^{-1}=-i$. This is (a). The displacements are sums, hence they commute, and $i,j,k$ are linearly independent, hence there is no relation except the opposite pairs. This gives (b) and (c). The elements of $\mathcal H$ with zero real part cannot have half-integer components, hence they are the integer combinations of $i,j,k$. The formula is in \cite{C15}.
\end{proof}

Thus \emph{the number six is counted and not assumed}. Four vertices can be divided into two pairs in three ways, each division is a half turn, and each half turn has two signs. In words, \emph{a door is a motion that, done twice, is a complete turn}. The cube has $18$ motions of this type, the icosahedron $30$ and the triangle none.

\begin{figure}[ht]\centering
\resizebox{.9\textwidth}{!}{\begin{tikzpicture}[line cap=round,line join=round]
\draw[->,>=stealth,gray,thick] (-.6,-2.05)--(12.3,-2.05);\node[gray!70!black,font=\small] at (12.75,-2.05) {time};\draw[gray,thick] (0.00,-1.97)--(0.00,-2.13);\node[font=\small] at (0.00,-2.45) {$-1$};\draw[gray,thick] (2.75,-1.97)--(2.75,-2.13);\node[font=\small] at (2.75,-2.45) {$-\frac12$};\draw[gray,thick] (5.75,-1.97)--(5.75,-2.13);\node[font=\small] at (5.75,-2.45) {$0$};\draw[gray,thick] (8.75,-1.97)--(8.75,-2.13);\node[font=\small] at (8.75,-2.45) {$\frac12$};\draw[gray,thick] (11.50,-1.97)--(11.50,-2.13);\node[font=\small] at (11.50,-2.45) {$1$};\node[font=\small,align=center] at (0.00,2.6) {$-1$\\a complete turn};\node[font=\small,align=center] at (2.75,2.6) {eight thirds\\of a turn};\node[font=\small,align=center] at (5.75,2.6) {six half turns:\\the doors};\node[font=\small,align=center] at (8.75,2.6) {eight thirds\\of a turn};\node[font=\small,align=center] at (11.50,2.6) {$1$\\do nothing};\fill[gray!70] (0.00,0) circle(.04);\fill[gray!70] (2.75,0) circle(.04);\fill[gray!70] (5.75,0) circle(.04);\fill[gray!70] (8.75,0) circle(.04);\fill[gray!70] (11.50,0) circle(.04);\draw[gray!65] (1.726,-0.860)--(2.358,-0.401);\draw[gray!65] (2.358,1.065)--(2.358,-0.401);\draw[gray!65] (1.726,0.606)--(1.726,-0.860);\draw[gray!65] (1.726,0.606)--(2.358,1.065);\draw[gray!65] (3.774,-0.606)--(2.358,-0.401);\draw[gray!65] (3.142,-1.065)--(1.726,-0.860);\draw[gray!65] (3.142,-1.065)--(3.774,-0.606);\draw[gray!65] (3.774,0.860)--(2.358,1.065);\draw[gray!65] (3.774,0.860)--(3.774,-0.606);\draw[gray!65] (3.142,0.401)--(1.726,0.606);\draw[gray!65] (3.142,0.401)--(3.142,-1.065);\draw[gray!65] (3.142,0.401)--(3.774,0.860);\shade[ball color=orange!85] (2.358,-0.401) circle(0.115);\shade[ball color=orange!85] (2.358,1.065) circle(0.123);\shade[ball color=orange!85] (3.774,-0.606) circle(0.125);\shade[ball color=orange!85] (3.774,0.860) circle(0.133);\shade[ball color=orange!85] (1.726,-0.860) circle(0.137);\shade[ball color=orange!85] (1.726,0.606) circle(0.145);\shade[ball color=orange!85] (3.142,-1.065) circle(0.147);\shade[ball color=orange!85] (3.142,0.401) circle(0.155);\draw[gray!65] (7.726,-0.860)--(8.358,-0.401);\draw[gray!65] (8.358,1.065)--(8.358,-0.401);\draw[gray!65] (7.726,0.606)--(7.726,-0.860);\draw[gray!65] (7.726,0.606)--(8.358,1.065);\draw[gray!65] (9.774,-0.606)--(8.358,-0.401);\draw[gray!65] (9.142,-1.065)--(7.726,-0.860);\draw[gray!65] (9.142,-1.065)--(9.774,-0.606);\draw[gray!65] (9.774,0.860)--(8.358,1.065);\draw[gray!65] (9.774,0.860)--(9.774,-0.606);\draw[gray!65] (9.142,0.401)--(7.726,0.606);\draw[gray!65] (9.142,0.401)--(9.142,-1.065);\draw[gray!65] (9.142,0.401)--(9.774,0.860);\shade[ball color=orange!85] (8.358,-0.401) circle(0.115);\shade[ball color=orange!85] (8.358,1.065) circle(0.123);\shade[ball color=orange!85] (9.774,-0.606) circle(0.125);\shade[ball color=orange!85] (9.774,0.860) circle(0.133);\shade[ball color=orange!85] (7.726,-0.860) circle(0.137);\shade[ball color=orange!85] (7.726,0.606) circle(0.145);\shade[ball color=orange!85] (9.142,-1.065) circle(0.147);\shade[ball color=orange!85] (9.142,0.401) circle(0.155);\fill[blue!30,opacity=.28] (4.335,0.205)--(5.750,-1.466)--(6.382,0.459)--cycle;\fill[blue!30,opacity=.28] (4.335,0.205)--(5.750,1.466)--(6.382,0.459)--cycle;\fill[blue!30,opacity=.28] (7.165,-0.205)--(5.750,-1.466)--(6.382,0.459)--cycle;\fill[blue!30,opacity=.28] (7.165,-0.205)--(5.750,1.466)--(6.382,0.459)--cycle;\fill[blue!30,opacity=.28] (4.335,0.205)--(5.750,-1.466)--(5.118,-0.459)--cycle;\fill[blue!30,opacity=.28] (4.335,0.205)--(5.750,1.466)--(5.118,-0.459)--cycle;\fill[blue!30,opacity=.28] (7.165,-0.205)--(5.750,-1.466)--(5.118,-0.459)--cycle;\fill[blue!30,opacity=.28] (7.165,-0.205)--(5.750,1.466)--(5.118,-0.459)--cycle;\draw[blue!55!black!60] (5.750,1.466)--(7.165,-0.205);\draw[blue!55!black!60] (5.750,1.466)--(4.335,0.205);\draw[blue!55!black!60] (5.750,-1.466)--(7.165,-0.205);\draw[blue!55!black!60] (5.750,-1.466)--(4.335,0.205);\draw[blue!55!black!60] (5.118,-0.459)--(7.165,-0.205);\draw[blue!55!black!60] (5.118,-0.459)--(4.335,0.205);\draw[blue!55!black!60] (5.118,-0.459)--(5.750,1.466);\draw[blue!55!black!60] (5.118,-0.459)--(5.750,-1.466);\draw[blue!55!black!60] (6.382,0.459)--(7.165,-0.205);\draw[blue!55!black!60] (6.382,0.459)--(4.335,0.205);\draw[blue!55!black!60] (6.382,0.459)--(5.750,1.466);\draw[blue!55!black!60] (6.382,0.459)--(5.750,-1.466);\draw[blue!60!black,thick,dashed] (7.165,-0.205)--(4.335,0.205);\draw[blue!60!black,thick,dashed] (5.750,1.466)--(5.750,-1.466);\draw[blue!60!black,thick,dashed] (5.118,-0.459)--(6.382,0.459);\shade[ball color=blue!65!cyan] (6.382,0.459) circle(0.113);\shade[ball color=blue!65!cyan] (4.335,0.205) circle(0.125);\shade[ball color=blue!65!cyan] (5.750,-1.466) circle(0.127);\shade[ball color=blue!65!cyan] (5.750,1.466) circle(0.143);\shade[ball color=blue!65!cyan] (7.165,-0.205) circle(0.145);\shade[ball color=blue!65!cyan] (5.118,-0.459) circle(0.157);\node[font=\small,right=3pt] at (7.165,-0.205) {$i$};\node[font=\small,left=3pt] at (4.335,0.205) {$-i$};\node[font=\small,above=2pt] at (5.750,1.466) {$j$};\node[font=\small,right=3pt] at (5.750,-1.466) {$-j$};\node[font=\small,below left=1pt] at (5.118,-0.459) {$k$};\node[font=\small,above right=1pt] at (6.382,0.459) {$-k$};\shade[ball color=red!80] (0.000,0.000) circle(0.135);\shade[ball color=red!80] (11.500,0.000) circle(0.135);\end{tikzpicture}}
\caption{\emph{The $24$ motions of the tetrahedron, i.e., the neighbours of a point of the crystal, sorted by their real part, that we read as the time. They are a point, a cube, an octahedron, a cube and a point. The octahedron in the middle is the unit $K_6$ of \cite{C15}, and its three dashed diagonals join opposite doors.}}\label{fig:tim}
\end{figure}

The other motions are not lost (Fig.~\ref{fig:tim}). The doors are the neighbours at the same time. The motions $\pm1$ leave us in the same room, one step later or earlier. The other sixteen, i.e., the thirds of a turn, go by half a step in time to the centres of the cubes. Therefore the crystal at the integer times is the cubic lattice of the rooms, and at the half-integer times it is the lattice of their centres. The construction of \cite{C15} is \emph{the present} of the crystal of motions.

What have we joined? The solid gives the doors, and the sum gives the hypotheses of \cite{C15}. The sum is essential. If we compose the same six motions with the product, the order counts and the rooms are only eight, i.e., $\pm1$ and the doors, against (b) and (c). Also the converse is false. The sums of the products of the six doors are only the quaternions with integer components, i.e., the hypercubic lattice, and the sixteen thirds of a turn are not among them. Moreover \emph{this is not a second derivation of the number three}. That $i,j,k$ are independent is a property of the motions in dimension three, that we have already used. The two constructions agree because the rooms of \cite{C15} are the crystal at a fixed time. The edges of $K_6$ are not given by the solid.

\section{What does it say about our space?}
\subsection{What we assume} We assume that the places of the world are sums of motions. If we accept it, the request (a) of Theorem \ref{thm:main} says that nothing else is needed, i.e., each place is a motion with a size. We find it natural, but it is an assumption, and nothing forces nature to respect it. The same must be said for the crystal. The request (d) is weaker than it seems, because it does not speak of a regular form. It only says that the body does not already contain a special direction.

\subsection{Why the motions should not commute} The request (b) excludes the plane, and we want to understand if it has a physical reason. It would be nice to say that, if the motions commute, there is no action of a force on the spin of a particle. But \emph{this is false}. In \cite{C34} this action comes from the turns $\bar uv$ and $\bar vu$ of two steps $u,v$, and they are different also for the triangle, where it is a multiplication by an imaginary number.

The reason that remains is the simple one. If the motions commute, $gx\tilde g=x$ for every place $x$. In such a world we can turn a body, but we cannot turn a place around another one, and there are no directions. The request (b) says that \emph{turning is something that happens to the places}.

\subsection{The comparison with other arguments} The argument of Ehrenfest \cite{Ehr} starts from the law of the force, and it excludes the large dimensions because there the planets fall. Ours excludes them because there the motions do not add. The work which seems nearest in spirit is \cite{MM}, where the directions of space are related to the smallest quantum system. That system is the spinor, i.e., the same object of our Theorem \ref{thm:rep}. We do not know if there is a deeper relation.

\subsection{What changes in the series} In \cite{C7} the first assumption was that the world is made of the motions of a Platonic solid, with a complete turn equal to $-1$, and that their sums form a crystal. Now there is a body that prefers no line, in a space of any dimension. The new assumption is (a), (b), (c) and (d), and the dimension of space, the solid and, by Theorem \ref{thm:rep}, the sign of the complete turn are consequences. The hypotheses are not fewer than before. But \emph{the number three is not one of them}.

\section{The accounts}
\begin{table}[ht]\centering\small
\begin{tabular}{lp{11.6cm}}\toprule
proved & motions can be added only for $n\leq3$ (Thm.~\ref{thm:add}), in every representation that does not forget motions (Thm.~\ref{thm:rep}); the sums are ``do nothing'' and the directions only for $n=3$ (Thm.~\ref{thm:pla}); \textbf{the four requests give the dimension three and the tetrahedron}, and none of them can be omitted (Thm.~\ref{thm:main}); among the regular bodies only the simplex makes a crystal (Thm.~\ref{thm:sim}); the six doors are the elements of $\mathcal H$ with square $-1$, and they satisfy the hypotheses of \cite{C15} (Thm.~\ref{thm:doo})\\[2pt]
known & quaternions and rotations \cite{Ham}, the algebras of Clifford \cite{Cli}, the theorem of Frobenius \cite{Fro}; the regular bodies and their mirrors \cite{Cox}; the $24$-cell from the tetrahedron \cite{Dec,CSm}; the uniqueness of the tetrahedron among the solids \cite{C29}; the count of the rooms \cite{C15}\\[2pt]
assumed & places are sums of motions, taken around a point; the sum of two motions is a motion; a motion can turn a place; the sums are a crystal; the body prefers no line; for the physical reading, the real part is the time\\[2pt]
false & that the number of the families, or the discreteness, selects the dimension three; that the force on the spin needs motions that do not commute; that the doors give back all the motions\\[2pt]
open & why places should be sums of motions; why a crystal, and why no line is preferred; the sign of the time; everything that comes after the crystal\\\bottomrule
\end{tabular}\par\vspace{4pt}
\caption{\emph{The accounts of this work.}}\label{tab:led}
\end{table}

See Table \ref{tab:led}. The weak point is the first line of the assumptions. A sceptic can say that we have moved the question, because instead of asking why the dimension is three we ask why motions should be added. We agree. But the new question does not contain a number.

\section{Conclusions and future developments}
We started from two mirrors, that make a turn. In our space two mirrors are always sufficient, and for this reason the sum of two motions is a motion. In a larger space four mirrors have a volume, and the sum is lost. In the plane the motions do not turn anything. Between too much and too little there is only the number three. Then we took a body, without saying its form and its dimension, and we asked that it does not prefer any line and that its motions, if they are added, make a crystal. There is only the tetrahedron, with its six half turns, that are the six directions that every child knows.

We find it remarkable that the four requests exclude different things, as four keys of the same lock. Without the first one the $5$-cell is possible, without the second one the triangle, without the third one the cube, and without the last one a matchbox. None of them contains a number.

We leave some problems for future works. The first one is a reason for the sum itself. For the states of the smallest spin the request (a) follows from the superposition principle, if each state is a moved body and no continuous motion is invisible \cite{C39}. That a place is such a state remains an hypothesis. The second one is a reason for the crystal, because without the request (c) also the cube and the icosahedron remain, together with their duals. The third one is a toy model on the triangle. It would be definitely interesting to see which of the three waves and of the walls survive in a world with one direction less.

\subsection*{Reproducibility} The sums of random motions, the lemma on the plane up to dimension seven, the representations, thirteen regular bodies up to dimension five, the matchbox and the prism, the integer structure and the neighbours of the simplices, the one-handed numbers $g+\tilde g$, the triangle, the six doors, the glued graph and the action on the spin of Sec.~7.2 were computed with the script \texttt{space\_v2.py}.

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\end{document}